\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=0.94in,vmargin=0.84in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={The Exponential Error in von Neumann's NAND Reliability Estimate},pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={John von Neumann, reliable computation, NAND multiplexing, large deviations, gate errors, Lean 4}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\code}[1]{\texttt{#1}}
\title[Von Neumann's NAND reliability estimate]{The Exponential Error in von Neumann's\\ NAND Reliability Estimate}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{28 December 2026\quad\textnormal{DOI \href{https://doi.org/10.5281/zenodo.25728951}{10.5281/zenodo.25728951}}}
\keywords{John von Neumann, reliable computation, NAND multiplexing, large deviations, Lean 4}
\def\zipname{The Exponential Error in von Neumann's NAND Reliability Estimate.zip}
\IfFileExists{\zipname}{}{\def\zipname{Von_Neumanns_NAND_Reliability_Estimate_Lean.zip}}
\IfFileExists{\zipname}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\zipname} >>} file {\zipname}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (\zipname) /UF (\zipname) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(\zipname) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The Lean archive is embedded in the PDF.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\begin{document}
\begin{abstract}
In 1956 John von Neumann estimated the failure probability of a three-stage NAND network with $N$ lines per bundle and gate error $0.005$ by a Gaussian tail with decay rate $0.001922$. We show that this rate is false for valid inputs under fresh random matching. With both inputs $93\%$ active, the limiting rate lies between $0.001876861913$ and $0.001876861914$. Thus the Gaussian integral in (26) understates the risk by an exponentially growing factor. A 2010 editorial note had already questioned the conversion to (27). At the four tabulated sizes through $5\,000$ lines the probability is within $11\%$ of the integral. At $25\,000$ it is $2.72$ times the integral. At his fixed $7\%$ decoding level we locate the positive-input boundary near $0.01075284$, consistent with truncation to $0.0107$. We also correct the triplication coefficient from $152$ to $144$. Lean~4 verifies the proofs. The seven table rows also rely on its native compiler.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\textfloatsep}{10pt}\setlength{\intextsep}{9pt}
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\section{The estimate and the counterexample}
A bundle of $N$ lines encodes one at activity $\ge 0.93$ and zero at activity $\le 0.07$ \cite[\S\S10.2--10.5]{VN}. An ideal NAND gate outputs zero on a pair of ones and one otherwise. Two further NAND stages each pair two copies of the preceding output. Each stage uses a fresh uniform relative permutation and independent gate flips of probability $\eps$ \cite[\S10.2.1]{VN}. For inputs encoding one, failure means final activity $>0.07$. Write $p_N(x)$ for its probability with $xN$ active lines in each input.

At $\eps=1/200$ the estimates in \cite[p.~84, (26)--(27)]{VN} are
\[
 Q_s(N)=\frac{1}{\sqrt{2\pi}}\int_{s\sqrt N}^{\infty}e^{-t^2/2}\dd t,\qquad
 R(N)=\frac{6.4}{\sqrt N}\,10^{-8.6N/10000}.
\]
The printed $s$ is $0.062$. The earlier editorial correction is discussed in \S5.

\begin{theorem}\label{th:main}
For $N=100000m$, $m\ge1$, let $p_N=p_N(0.93001)$. Then
\[
 p_N > \frac{\exp(-0.00189N)}{(N+1)^{12}}. \tag{1}
\]
For every $A>0$, all sufficiently large $m$ and every $s\ge0.0615$,
\[
 p_N>Ae^{0.000001N}\max\{Q_s(N),R(N)\}.
\]
At $N=10^8$, $p_N>10^{1000}\max\{Q_{0.062}(N),R(N)\}$.
\end{theorem}

\begin{theorem}\label{th:rate}
For $x\in\{0.93,0.93001\}$, the limit $I(x)=\lim_{N\to\infty}-N^{-1}\log p_N(x)$ exists along all $N$ with $Nx$ integral. With natural logarithms,
\[
\begin{aligned}
 0.001876861913 &< I(0.93)    < 0.001876861914,\\
 0.001879085042 &< I(0.93001) < 0.001879085043.
\end{aligned} \tag{2}
\]
\end{theorem}

\section{A single path through the network}
Theorem~\ref{th:main} uses strictly admissible inputs. One such family suffices to rule out either estimate as a uniform exponential bound. Theorem~\ref{th:rate} quantifies the discrepancy both on this family and at the endpoint used for the historical table.

\begin{proof}[Proof of Theorem~\ref{th:main}]
For two inputs with $a$ active lines each, let $r$ be the number of matched pairs with two active lines. Among the $N-r$ ideal ones let $d$ flip to zero, and among the $r$ ideal zeros let $u$ flip to one. The new count is $N-r-d+u$. The probability of the specified counts is
\[
 \frac{\binom ar\binom{N-a}{a-r}}{\binom Na}
 B(N-r,d)B(r,u),\quad
 B(n,k)=\binom nk\frac{199^{n-k}}{200^n}. \tag{3}
\]
Indeed the active positions of the second bundle form a uniform $a$-subset relative to the first. The two flip counts then concern disjoint sets of gates.

Put $M=100000$. Multiply every entry in the five numerical columns below by $m$.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Stage & Input $a$ & Overlap $r$ & Down $d$ & Up $u$ & Output\\
\midrule
Executive & 93001 & 86444 & 60 & 487 & 13983\\
First restoration & 13983 & 2564 & 716 & 9 & 96729\\
Second restoration & 96729 & 93547 & 26 & 574 & 7001\\
\bottomrule
\end{tabular}
\end{center}
The final count exceeds $7000m$. The probability of this one path is the product of the three conditional probabilities in (3).

Define $W(n,k)=n^n/[k^k(n-k)^{n-k}]$ for $0<k<n$. Then
\[
 \frac{W(n,k)^m}{nm+1}\le\binom{nm}{km}\le W(n,k)^m. \tag{4}
\]
In the binomial expansion of $(k+(n-k))^{nm}$, the term indexed by $km$ is maximal. The ratio of the term at $i+1$ to the term at $i$ is $(nm-i)k/[(i+1)(n-k)]$. The maximal term lies between the average and the sum of the terms, proving (4).

Set $F(n,k)=W(n,k)199^{n-k}/200^n$. For the unscaled rows put
\[
 P=\prod_{(a,r,d,u)}
 \frac{W(a,r)W(M-a,a-r)}{W(M,a)} F(M-r,d)F(r,u).
\]
Each row has four numerator binomial coefficients and one denominator coefficient. Applying (4) gives $p_N\ge P^m/(N+1)^{12}$. The only large numerical comparison is
\[
                  201^{37800}P>200^{37800}. \tag{5}
\]
For a direct way to check (5), start with the fraction $201^{37800}/200^{37800}$. For each factor $W(n,k)$ in the numerator multiply the top by $n^n$ and the bottom by $k^k(n-k)^{n-k}$, reversing the operation for denominator factors. Include the flip weights $199^{M-d-u}/200^M$ for each row. Comparing the resulting integers gives (5). The Lean kernel performs this comparison in \code{VN.cert}. Since $(201/200)^{37800}\le e^{189}$, (1) follows.

For $x>0$, replacing $1$ by $t/x$ in the Gaussian integral gives the upper bound $e^{-x^2/2}/(x\sqrt{2\pi})$. Both $0.0615^2/2$ and $0.00086\log 10$ exceed $0.00189+0.000001$. The remaining exponential dominates $(N+1)^{12}$. At $N=10^8$ both printed estimates are at most $e^{-192200}$. Since $N+1<10^9$ and $10^{1108}<e^{3200}$, (1) proves the finite claim. Here $2.25<\log 10<2.5$ suffices.
\end{proof}

\section{A matching upper bound over all paths}
The single path in Theorem~\ref{th:main} suffices to refute the exponential estimate. We now bound the probability using the best path without assuming that our example is optimal.

\medskip
\noindent\textbf{Finite path bound.}
For two equal input counts $a\le N$, write $p$ for the probability that the final count exceeds $0.07N$. In each feasible row of (3) replace every binomial coefficient $\binom nk$ by $W(n,k)$, with $0^0=1$. Keep the flip probabilities unchanged. Write $S_N(a)$ for the maximum product of the three resulting row weights over failing paths, or zero if there is none. Then
\[
             \frac{S_N(a)}{(N+1)^{12}}\ \le\ p\ \le\ (N+1)^{12} S_N(a). \tag{6}
\]
\begin{proof}
At $k=0,n$ the coefficient and $W$ both equal one. For the other cases apply (4) with $m=1$. The four numerator coefficients in each row cost at most $(N+1)^4$ in the lower bound. Take a maximizing path. For the upper bound the denominator in each row costs at most $N+1$, and each of the nine counts $r,d,u$ across the three rows has at most $N+1$ choices. Summing gives the factor $(N+1)^{3+9}$.
\end{proof}
This bound treats all three stages together. Maximizing a row weight without accounting for the next input can remove the paths that contribute most to the failure event. The Lean proof takes the maximum backwards, starting from the indicator of failure. Each summation over a count costs at most a factor $N+1$ relative to its largest summand.

For $S_N(a)>0$ the normalized negative logarithms of $p$ and $S_N(a)$ therefore differ by at most $12\log(N+1)/N$. It remains to identify the limit on the count grids and to bound its value globally.

\section{The limiting exponent for two input levels}
\noindent\textit{Proof of Theorem~\ref{th:rate}.} The printed rates $0.001922$ and $0.00086\log 10$ exceed $I(0.93)$ by about $2.4\%$ and $5.5\%$, respectively. The calculation is independent of the path in Theorem~\ref{th:main}.

\medskip
\noindent\textbf{From counts to fractions.}
Write $v,r,d,u$ for the input, overlap and two flip counts divided by $N$. A row is feasible if
\[
 \max(0,2v-1)\le r\le v,\qquad 0\le d\le 1-r,\qquad 0\le u\le r.
\]
Its output is $y=1-r-d+u$. Put $h(t)=t\log t$, $h(0)=0$, and define
\[
\begin{aligned}
 j(a,k)&=h(k)+h(a-k)-h(a),\\
 D(a,k)&=j(a,k)-k\log(1/200)-(a-k)\log(199/200),\\
 C(v,r,d,u)&=j(v,r)+j(1-v,v-r)-j(1,v)+D(1-r,d)+D(r,u).
\end{aligned}
\]
The row weight in (6) equals $\exp(-NC)$ by expansion of $W$. The terms in $\log N$ cancel. The convention at zero makes the identity valid even for an empty flip group, and $C$ is continuous up to every face.

\medskip
\noindent\textbf{The open failure event.}
Join three rows by $v_1=x$, $v_2=y_1$, $v_3=y_2$. Write $F$ for the sum of their costs. A strict path satisfies all row inequalities strictly and ends with $y_3>0.07$. A weak path uses non-strict inequalities throughout, including $y_3\ge0.07$. Let $I_*$ be the infimum of $F$ over strict paths. The witnesses below make this set nonempty and bound its costs from below.

Every weak path has cost at least $I_*$. Indeed, mix its nine coordinates with a fixed strict path, putting a positive fraction of the mass on the latter. Each constraint is affine after substitution of the intermediate outputs, so the mixture is strict. Let the mixing proportion decrease to zero and use continuity. This covers a path on the failure boundary even if it never occurs as an actual failure.

Conversely, fix a strict path $P$. Round each of its nine coordinates down to a multiple of $1/N$ and recompute both intermediate inputs. The resulting path $P_N$ converges to $P$. Since every inequality has positive slack, $P_N$ is a feasible failing count path for all sufficiently large admissible $N$. In particular $p_N(x)>0$ eventually. With $b_N=12\log(N+1)/N$, (6) now gives
\[
 I_*-b_N\le -N^{-1}\log p_N(x)\le F(P_N)+b_N .
\]
First let $N$ tend to infinity, then take the infimum over $P$. This proves $I(x)=I_*$. The argument requires neither an interchange of a limit with a minimum nor uniqueness of an optimizer.

\noindent\textbf{A lower bound valid for every strict path.}
Take six positive weights $T=(l,m,p,q,s,t)$ and set
\[
 A=(199s+t)/200,\qquad B=(s+199t)/200,\qquad
 Z(T)=lpB+(lq+mp+mq)A .
\]
Let $H(v)=h(v)+h(1-v)$. The one-row inequality we need is
\[
 C\ge v\log(lp)+(1-v)\log(mq)-2H(v)
     +y\log s+(1-y)\log t+1-Z(T). \tag{7}
\]
To see this, use $h(a)\ge a\log b+a-b$ for $a\ge0$, $b>0$. For a flip group of mass $a>0$, choose weights $e,f>0$ for flipped and unflipped gates and put $U=(e+199f)/200$. Apply the inequality to $k,a-k$ at $b=ae/(200U),199af/(200U)$, respectively. This gives
\[
 D(a,k)\ge k\log e+(a-k)\log f-a\log U.
\]
Use $(e,f)=(t,s)$ for downward flips and $(s,t)$ for upward flips. The first three terms of $C$ sum to the four cell values of $h$ minus $2H(v)$. Apply the same tangent inequality to $r,v-r,v-r,1-2v+r$ at $lpB,lqA,mpA,mqA$. The terms in $\log A,\log B$ cancel, proving (7).

Choose three tuples $T_j$. Before using (7), modify their weights as follows, leaving the other entries unchanged.
\[
\begin{aligned}
 1:\quad &(s_1,t_1)\mapsto(s_1y_1,t_1(1-y_1)),\\
 2:\quad &(l_2,m_2)\mapsto(l_2y_1,m_2(1-y_1)),\\
 3:\quad &(l_3,m_3,p_3,q_3)\mapsto
 (l_3y_2,m_3(1-y_2),p_3y_2,q_3(1-y_2)).
\end{aligned}
\]
These entries are positive on strict paths. Denote the resulting normalizers by $Z_1(y_1),Z_2(y_1),Z_3(y_2)$. Require each to be at most one on $[0,1]$ and $s_3\ge t_3$. The first two functions are affine, so it suffices to check both endpoints. For $Z_3(z)-1=az^2+bz+c$, the certificates give $a<0$ and $b^2\le4ac$. Completing the square then proves the bound for every real $z$.

On adding the three inequalities the modifications contribute $2H(y_1)+2H(y_2)$, exactly canceling the internal entropy terms. The remaining affine terms in $y_1,y_2$ are bounded below by their smaller endpoint values. The last output contributes at least its value at $0.07$ since $s_3\ge t_3$. Thus
\[
\begin{aligned}
 I(x)\ge{}&x\log(l_1p_1)+(1-x)\log(m_1q_1)-2H(x)\\
 &+\sum_{j=1}^2\min\{\log(s_jl_{j+1}p_{j+1}),\log(t_jm_{j+1}q_{j+1})\}\\
 &+0.07\log s_3+0.93\log t_3 .
\end{aligned}\tag{8}
\]
The calculation first bounds every strict cost from below, supplying the boundedness used in defining $I_*$. No convexity assumption on the full three-stage cost is needed.

\noindent\textbf{Finding the weights.}
We tilted the output of each row by giving bit one a relative weight $w$ and starting the two input bits at a common Bernoulli parameter $z$. We sought matching output and next-input means, with first input $x$ and last output $0.07$. The resulting weights were rescaled to account for the factors of $y_j$ and $1-y_j$ in (7), then rounded to rationals with a small downward adjustment of the output weights. Only the inequalities on the resulting numbers enter the proof.

\medskip
\noindent\textbf{Numerical certificates for (2).}
Divide every entry of Table~\ref{tab:proof} by $10^{20}$. The first three groups specify the weights in (8). The final group gives the strict path for the upper bound. In both columns the last output is exactly $0.07+10^{-20}$.
\begin{table}[htbp]\centering
\small\caption{Weights for the lower bound and paths for the upper bound, in units of $10^{-20}$.}\label{tab:proof}
\begin{tabular}{@{}lrr@{}}
\toprule
Parameter & $x=0.93$ & $x=0.93001$\\
\midrule
$l_1$ & $93689750987434615556$ & $93691038674610190764$\\
$m_1$ & $6310249012565384444$ & $6308961325389809236$\\
$p_1$ & $93689750987434615556$ & $93691038674610190764$\\
$q_1$ & $6310249012565384444$ & $6308961325389809236$\\
$s_1$ & $793645594444888167716$ & $793796083942287311848$\\
$t_1$ & $114416584030931264645$ & $114413456967323900950$\\
\midrule
$l_2$ & $94938330365923509201$ & $94935429913260717954$\\
$m_2$ & $100822985321809490953$ & $100823334303105410350$\\
$p_2$ & $13277388896031169589$ & $13275282826002001872$\\
$q_2$ & $86722611103968830411$ & $86724717173997998128$\\
$s_2$ & $98949879952420896926$ & $98949364055934207093$\\
$t_2$ & $145720377546795132156$ & $145754379724090534345$\\
\midrule
$l_3$ & $100579045195209803839$ & $100579362707279641508$\\
$m_3$ & $82881003442046332785$ & $82871381045499681978$\\
$p_3$ & $100579045195209803839$ & $100579362707279641508$\\
$q_3$ & $82881003442046332785$ & $82871381045499681978$\\
$s_3$ & $120765123906198923305$ & $120779207398667166684$\\
$t_3$ & $98722316098708416931$ & $98721607795341575128$\\
\midrule
$r_1$ & $86441717430879576911$ & $86443564203164032748$\\
$d_1$ & $60142975861727467$ & $60130711383488707$\\
$u_1$ & $487137844058509788$ & $487181204261675049$\\
$r_2$ & $2564768214827542966$ & $2564550817606919289$\\
$d_2$ & $715757433842676154$ & $715928523045909875$\\
$u_2$ & $8721890458939762$ & $8719078272901338$\\
$r_3$ & $93545114109941682091$ & $93545188442451055372$\\
$d_3$ & $26407598576842807$ & $26404039173559941$\\
$u_3$ & $571521708518524899$ & $571592481624615314$\\
\bottomrule
\end{tabular}
\end{table}
The first three groups in Table~\ref{tab:proof} satisfy the polynomial tests above. Substitution in (8) gives the strict lower bounds in (2). Evaluation of $F$ on the last group gives the strict upper bounds. The archive checks each inequality by rational arithmetic and proved logarithm bounds.

For the logarithms, a proposed bound $b$ on $\log z$ reduces to either $z\le e^b$ or $1/z\le e^{-b}$. For $w=b$ or $-b$ with $1+w/2^{72}\ge0$, the inequality $1+t\le e^t$ gives
\[
             (1+w/2^{72})^{2^{72}}\le e^w .
\]
Starting with $1+w/2^{72}$, square 72 times, rounding down after each step in units of $1/(10^{34}2^{72})$. Every intermediate quantity stays nonnegative. The resulting rational lower bound suffices for each comparison. Lean checks the integer calculations in its kernel. This proves Theorem~\ref{th:rate}.\hfill$\square$

\section{What happens at the seven tabulated sizes}

\noindent\textbf{The earlier correction.}
The editorial footnote in the transcription with Godfrey's June 2010 chronology says that \textquotedblleft equation (27) is in error\textquotedblright\ \cite[p.~44, footnote]{Pierce}. The editor also judged the original numbers adequate for their purpose. At $N=25\,000$ the transcription gives von Neumann's $1.2\times10^{-23}$ alongside $5.52\times10^{-23}$, a ratio of $4.6$. The February 2019 revision softens the note. It says that the last approximation in (26) and formula (27) both come close to the original table \cite[p.~44, footnote]{Godfrey19}.

Equation (26) contains both the integral $Q=Q_{0.062}$ and its large-$N$ approximation
\[
 M(N)=\frac{\exp(-0.001922N)}{0.062\sqrt{2\pi N}}.
\]
The editor's figures closely track $M$. For example, at $1\,000$ lines the editor gives $0.0298$, while $M$ gives $0.02977$ and $Q$ gives $0.02496$. At $25\,000$ lines, $M$ gives $5.517\times10^{-23}$, $Q$ gives $5.461\times10^{-23}$ and (27) gives $1.280\times10^{-23}$. The note compares the historical table with values derived from (26). Theorem~\ref{th:main} compares the network directly with $Q$, so correcting (27) leaves the discrepancy in the exponent.

\medskip
\noindent\textbf{The network calculation.}
Both input bundles have exactly $xN$ active lines. The table uses the permitted endpoint $x=0.93$ at every size on page 84 of \cite{VN}. The strict interior example in Theorem~\ref{th:main} uses $x=0.93001$ and requires larger bundles. Failure in both cases means that the final count strictly exceeds $0.07N$.
\begin{center}
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$N$ & Original table \cite{VN} & $p_N(0.93)$ & $p_N(0.93)/Q$ & $p_N(0.93)/R$\\
\midrule
$1\,000$ & $2.7\times10^{-2}$ & $2.228\times10^{-2}$ & $0.892$ & $0.797$\\
$2\,000$ & $2.6\times10^{-3}$ & $2.631\times10^{-3}$ & $0.947$ & $0.965$\\
$3\,000$ & $2.5\times10^{-4}$ & $3.406\times10^{-4}$ & $0.996$ & $1.108$\\
$5\,000$ & $4.0\times10^{-6}$ & $6.378\times10^{-6}$ & $1.095$ & $1.406$\\
$10\,000$ & $1.6\times10^{-10}$ & $3.889\times10^{-10}$ & $1.378$ & $2.419$\\
$20\,000$ & $2.8\times10^{-19}$ & $1.969\times10^{-18}$ & $2.168$ & $6.897$\\
$25\,000$ & $1.2\times10^{-23}$ & $1.484\times10^{-22}$ & $2.718$ & $11.598$\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{How the table was checked.}
Starting with the failure indicator multiplied by $10^{55}$, work backwards through (3). Start each binomial row with $\lfloor 10^{138}(199/200)^n\rfloor$ and multiply successive weights by $(n-i)/(199(i+1))$, rounding down. Use exact integer overlap weights. All omitted terms are nonnegative. Rounding every division down thus gives a lower bound. Repeat for the complementary event and subtract from one to obtain an upper bound. Lean encloses each probability in an interval of width $2\times10^{-37}$ and checks all three rounded columns. We give the comparison with the integral below.

\medskip
\noindent\textbf{Scale.}
On its own grid the bound (1) first exceeds $Q$ at $N=5\,700\,000$. At $10^8$ lines the bound is about $2.20\times10^{-82178}$. The factor in Theorem~\ref{th:main} measures relative error at extremely small probabilities.

\medskip\noindent\textbf{Enclosing the probability.} Let $L_f,L_s$ be the integer outputs for failure and success, with $S=10^{55}$. The two events partition the output counts, including equality at $0.07N$ on the success side. Positivity of the transition weights and induction backwards over the stages give
\[
             L_f/S\le p_N(0.93)\le 1-L_s/S.
\]
Only a band of each array needs to be stored. Reading zero outside a band or stopping a row sum early can only decrease either lower bound. No estimate of the omitted tail is needed. An independent forward calculation in \code{table.py} provides a cross-check.

\medskip
\noindent\textbf{The integral.}
For $z=0.062\sqrt N$ put $X=z^2$ and
\[
 m_k=\int_z^\infty(t-z)^k e^{-t^2/2}\dd t .
\]
Integration by parts gives $m_1=e^{-X/2}-zm_0$ and $m_{k+2}=(k+1)m_k-zm_{k+1}$. The boundary terms vanish by exponential decay. Nonnegativity gives $0\le zm_{k+1}\le(k+1)m_k$. If $l m_{k+1}\le zm_{k+2}\le u m_{k+1}$ with $l,u\ge0$, substitution yields
\[
 \frac{X(k+1)}{X+u}m_k\le zm_{k+1}\le\frac{X(k+1)}{X+l}m_k .
\]
Starting at depth 40 for $N=1\,000$ and at smaller depths for the larger sizes, iterate downwards with outward rational bounds. At $k=0$, the resulting $l,u$ give
\[
 (X+l)m_0\le z e^{-X/2}\le (X+u)m_0 .
\]
Divide by $\sqrt{2\pi}$ to compare with $Q$. Squaring the positive quantities reduces the endpoint tests to rational bounds for $\pi$ and the logarithm certificates of \S4. For $R$ use $\log R=\log 6.4-\frac12\log N-0.00086N\log 10$. The resulting intervals for $p_N,Q,R$ imply strict inequalities on both sides of each displayed rounding.

\medskip
\noindent\textbf{The size of the single-path bound.}
Write $D_N$ for the right side of (1). At depth zero the same inequalities give $MX/(X+1)\le Q\le M$, so for $N\ge100\,000$ we have $\log M-0.01\le\log Q$. The difference
\[
 \log D_N-\log M=0.000032N-12\log(N+1)+\log 0.062+\tfrac12\log(2\pi N)
\]
is below $-0.01$ throughout $100\,000\le N\le5\,600\,000$. To check this, split at $4\,000\,000$ and $5\,400\,000$, bounding the negative term at the left endpoint and the increasing terms at the right. At $5\,700\,000$ the difference is positive. This establishes the first crossing for the bound on its grid. The network itself can cross earlier.

\medskip
\noindent\textbf{Relative error.}
The same bounds give $-\log Q/N\to0.001922$, and the formula for $\log R$ gives $-\log R/N\to0.00086\log 10$. Subtracting the limit in (2), we obtain for each of the two input sequences
\[
 \frac1N\log\frac{p_N(x)}{Q(N)}\to0.001922-I(x),\qquad
 \frac1N\log\frac{p_N(x)}{R(N)}\to0.00086\log 10-I(x).
\]
Both limits are positive. This gives the exponential growth rates of the two relative discrepancies.

\section{Locating the positive-input boundary}
At these decoding levels, von Neumann states that when $\eps\ge0.0107$ the malfunction probability has a positive lower bound independent of $N$ \cite[pp.~83--84]{VN}. The number is consistent with truncation of the positive-input boundary. Taking it as an exact threshold changes the conclusion.
\begin{proposition}\label{th:cutoff}
At $\eps=43/4000=0.01075$, every pair of valid input counts has probability at most $3276\,(125000)^2/N$ of failing to produce the required output. Thus the worst-case probability tends to zero.
\end{proposition}
\begin{proof}
Write $T(t)=1-\eps-(1-2\eps)t$, $G(x)=T(x^2)$ and $J(t)=G(G(T(t)))$. For input fractions $x,y$, the deterministic three-stage prediction is $J(xy)$. Each map $T,G$ decreases on $[0,1]$ and sends it into itself. Hence $J$ decreases. With $\delta=1/125000$, direct rational evaluation gives
\[
 J(0.93^2)\le0.07-\delta,\qquad J(0.07)\ge0.93+\delta.
\]
Two positive inputs have $xy\ge0.93^2$. A negative input gives $xy\le0.07$. In either case a failure requires the final count to deviate from $N J(xy)$ by at least $N\delta$.

To justify this comparison uniformly, let the input counts be $a,b$. The overlap has law
\[
 H(r)=\binom ar\binom{N-a}{b-r}\bigg/\binom Nb,\qquad 0\le r\le b.
\]
Its mean is $\mu=ab/N$ and its variance is at most $N$. Indeed, Vandermonde's identity gives normalization. For $a,b>0$, multiplying $H(r)$ by $r$ gives $\mu$ times the overlap law at $r-1$ with parameters $N-1,a-1,b-1$. This proves the mean identity and gives $\E r^2\le\mu(1+\mu)$ since the reduced mean is at most $\mu$. A zero input count gives overlap zero, as does the reduced empty population. The analogous index shift for a binomial count with $l$ trials gives mean $l\eps$ and variance at most $l$.

Let $Y=N-r-d+u$ be the output count. For a real target $z$, subtracting the conditional means of the flips expresses $Y-z$ as the sum of $NT(xy)-z$, the term $-(1-2\eps)(r-\mu)$ and two centered flip terms. Squaring and averaging gives
\[
             \E(Y-z)^2\le12N+4(NT(xy)-z)^2. \tag{9}
\]
We used $(\sum_{j=1}^4 v_j)^2\le4\sum_{j=1}^4 v_j^2$ and bounded each random second moment by $N$.

For a restoration stage with input count $i$ and reference fraction $v\in[0,1]$, take $z=NG(v)$. Since $|G(i/N)-G(v)|\le2|i/N-v|$, (9) bounds its conditional squared error by $12N+16(i-Nv)^2$. Applying this twice after the first stage gives a final mean square at most $12(1+16+16^2)N=3276N$. Divide by $(N\delta)^2$ to finish.
\end{proof}

\noindent The positive-input boundary equation $J_\eps(0.93^2)=0.07$ has a unique root in $[0,0.011]$, lying in
\[
                 (0.01075283862283887,\,0.01075283862283888).
\]
On that parameter range the first output is at most $0.15$ and the second at least $0.95$. The three outputs successively increase, decrease and increase with $\eps$, since $T_\eps(t)$ has slope $2t-1$ in $\eps$. The endpoint signs follow by substitution. This locates the positive-input boundary for the specified rule. We make no claim at equality. The bound in Proposition~\ref{th:cutoff} becomes less than one only for $N>51\,187\,500\,000\,000$. Han et al.\ \cite[p.~333]{H05} also report $0.0107$ for NAND gates with inverters.

\medskip
\noindent\textbf{Allowing the decoding level to vary.}
Sadek, Nikoli\'c and Forshaw \cite[p.~192, abstract]{SNF} report a noise limit of about $0.01077$ for a related parallel restitution scheme. The fixed level matters in this comparison. Varying the level in our deterministic test gives the same rounded value independently.

Let $E_*$ be the supremum of $\eps\in[0,1/2]$ for which some $0<q<1/2$ satisfies
\[
 J_\eps((1-q)^2)<q,\qquad J_\eps(q)>1-q .
\]
These are the two strict boundary tests for levels $q,1-q$. We obtain
\[
             0.010770675\le E_*\le 0.010770676 .
\]
This concerns the deterministic test alone. The fixed-level result uses $q=0.07$.

\begin{proof}
Put $a=0.07321862848$ and $b=0.010770676$. Substitution of $q=a$ at the lower endpoint gives both strict inequalities. For the upper bound write $P(q)=J_b((1-q)^2)-q$. On each interval $[l,r]=[0,a],[a,0.29]$, expand
\[
 (r-l)^8P(q)=\sum_{j=0}^8 c_j(q-l)^j(r-q)^{8-j}.
\]
All nine coefficients on each interval are positive. They can be obtained by expanding $(1+t)^8 P((l+rt)/(1+t))$ in $t$. The two rational identities and signs are checked in \code{Level.lean}. Thus $P(q)>0$ on $[0,0.29]$.

For $b\le\eps\le 1/2$, $T_\eps(u)$ lies between $T_b(u)$ and $1/2$. Write $x_\eps=T_\eps((1-q)^2)$ and $y_\eps=G_\eps(x_\eps)$. For $q\le0.29$ we have $x_b\le1/2$ and $y_b\ge1/2$, so $x_\eps\ge x_b$ and $y_\eps\le y_b$. Hence $G_\eps(y_\eps)\ge\min\{G_b(y_b),1/2\}\ge q$.

For $0.29<q\le0.4$, we have $x_\eps\ge0.49$, $y_\eps\le0.76$ and $G_\eps(y_\eps)\ge0.4$. For $0.4<q<1/2$, we have $x_\eps\ge1/2$. If $\eps\le0.2$ then $x_\eps\ge0.58$, giving $y_\eps\le0.7$. If $\eps\ge0.2$ then $y_\eps\le G_{0.2}(1/2)=0.65$. Either way $G_\eps(y_\eps)\ge1/2$. This excludes the first strict inequality in all cases.
\end{proof}

\section{The triplication coefficient}
A separate construction in \cite[\S8.4, p.~69]{VN} leads to a cubic. Immediately after (13) the small root is given as $4\eps+152\eps^2+\cdots$. It persists in \cite[\S8.4]{CW} and \cite{Pierce}.
\begin{proposition}\label{th:taylor}
For $0<\eps\le 10^{-3}$, the smallest positive root $x$ of
\[
                  x=4\eps+3(1-2\eps)(3x^2-2x^3)
\]
satisfies $|x-4\eps-144\eps^2|\le20000\eps^3$. In particular,
\[
                      \lim_{\eps\downarrow0}\frac{x-4\eps}{\eps^2}=144.
\]
\end{proposition}
\begin{proof}
Subtract the right side from the left. The difference is negative at zero and nonnegative at $5\eps$, and is strictly increasing between them, as follows by subtracting its values at two points. Thus the smallest positive root lies in $(0,5\eps]$. Its equation gives $0\le x-4\eps\le9x^2\le225\eps^2$. Consequently
\[
 x-4\eps-144\eps^2
 =9(x-4\eps)(x+4\eps)-18\eps x^2-6(1-2\eps)x^3.
\]
The absolute value is bounded by $(9\cdot225\cdot9+18\cdot25+6\cdot125)\eps^3$, proving both claims.
\end{proof}

\section{Scope and verification}
Von Neumann already noted that the exponential coefficient can change away from the mean \cite[pp.~79--80]{VN}. Our comparison quantifies the effect in his three-stage calculation. The Gaussian tail equivalent remains valid. The error comes from applying the Gaussian tail to this network. The general possibility of reliable computation is unaffected.

Pippenger \cite{Pip} surveys the reliability problem. For NAND multiplexing, Han and Jonker \cite{Han} study device architectures, Norman et al.\ \cite{PRISM} distinguish permutations from resampling, and Roelke et al.\ \cite{RBB} account for dependent inputs. Qi et al.\ \cite{QGF} study stationary distributions. Evans and Schulman \cite{ES} determine a noise threshold for formulas with odd fan-in. Our comparison fixes three stages, the decoding rule and the initial counts.

The two rates in (2) answer different questions. At exactly $93\%$ activity we can compare all seven historical sizes. Moving to $93.001\%$ makes the input admissible even under a strict reading of the decoding rule. Both rates are below the Gaussian exponent. For two positive inputs the endpoint is the natural worst-case candidate. Under a common permutation, enlarging either active set can only increase the overlap. The three NAND stages reverse the direction three times. We do not compare this case with failure on a negative input. A single admissible pair suffices for the uniform comparison. Fixed wiring reused in a feedback loop raises a separate question \cite[\S11.2]{VN}.

\smallskip\noindent{\footnotesize\textbf{Formal verification.} Lean 4.37.1 verifies both theorems, both propositions, the fixed and variable decoding bounds, (6), and the calculated columns and scale comparisons in \S5. Only the seven large integer evaluations use \code{native\_decide}, which also trusts Lean's compiler and runtime. The limit proofs use only standard Lean axioms. Historical attributions are outside the formal model. The \href{https://doi.org/10.5281/zenodo.25728951}{Zenodo record (DOI 10.5281/zenodo.25728951)} includes the Lean archive as a separate ZIP with the sources, build log and reproduction scripts. \leanarchive\par}
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}